\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{1F6555}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Racing a word backwards},pdfauthor={Jaden Wong},pdfsubject={Reversal bias in binary pattern races}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Probability}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Racing a word backwards\par}
\vspace{.55em}
\noindent{\Large Reversal bias in binary pattern races\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 60C05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Toss a fair coin until a prescribed binary word or its reversal occurs. We classify the winner of the probability comparison by the longest length at which the two ends disagree about being palindromes. We give the exact extremal odds and show that the fraction of fair races converges exponentially fast to a collision probability for two independent infinite sequences. An enumeration through length sixteen records exact maxima by minority count and longest palindromic end.
\end{abstract}
\section{An unequal race between equally likely words}
Compare $100$ and $001$. Each has chance $1/8$ to appear in the first three tosses. Yet $100$ wins the race with probability $3/4$. In fact if the first two tosses are zeros the next one completes $001$ after possibly more zeros. Otherwise the first run of at least two zeros after a one completes $100$ before $001$ can occur.

Let $a$ be a word of length $n\ge2$ which differs from its reversal $b$. Write $p$ for the probability that $a$ occurs first in independent fair bits. Occurrences may overlap. The game ends almost surely with finite expected duration because successive disjoint blocks of length $n$ each have probability $2^{1-n}$ of matching one of the targets. More precisely, the first block equal to either word gives an upper bound on the stopping time in blocks.

This is a constrained version of Penney's game \cite{penney}. Instead of choosing a response arbitrarily, the second player uses the opposite reading direction. This restriction makes the two self-overlap sums equal and turns the two cross-overlap sums into palindrome tests.

\section{Overlap accounting}
For two words $x,y$ of length $n$ put
\[
 O(x,y)=\sum_{j=1}^n 2^j
 \mathbf 1\{\text{last $j$ bits of $x$ equal first $j$ bits of $y$}\}.
\]
Write $C=O(a,a)=O(b,b)$, the equality following by reversal. Write $P=O(b,a)$ and $S=O(a,b)$. A term in $P$ means that the prefix of $a$ is a palindrome. A term in $S$ means the same about its suffix. Neither contains the full length.

\begin{thm}
The forward chance is
\[
 p=\frac{C-P}{2C-P-S}.
\]
If the two sets of proper palindromic lengths agree, the race is fair. Otherwise inspect the largest length present on only one side. The forward word is favored exactly when that length belongs to the suffix.
\end{thm}
\begin{proof}
Fix a target $y$ equal to one of the two words. Before each toss while the race is live, introduce one unit of capital. Bet that unit on the first bit of $y$, doubling on success and losing it on failure. After a success bet the entire holding on the next prescribed bit, repeating until the race ends or the holding is lost. Each stake retains its expected value over a fair toss.

Stop at the earlier of the end of the race and toss $M$. The expected surviving capital equals the expected number of introduced units by summing the one-step conditional expectations. No live holding is older than $n$ tosses and there is at most one holding of each age. The total is bounded by $\sum_{j=1}^n 2^j$, independently of $M$. Passing to the limit gives expected duration equal to expected terminal capital. With winning word $x$, the latter capital is exactly $O(x,y)$ since every surviving start matches a suffix of the observed word.

Using the two targets successively now gives
\[
 p C+(1-p)P=p S+(1-p)C .
\]
As $C\ge2^n$ and $P,S\le2^n-2$, solving gives the claimed expression. Its difference from one half has the sign of $S-P$. The largest noncancelling power of two exceeds all lower powers combined.
\end{proof}

\section{Extremal words}
\begin{prop}
For every allowed word,
\[
 2^{1-n}\le p\le1-2^{1-n}.
\]
For $n\ge3$ the upper extremizers consist of one initial bit followed by $n-1$ copies of the opposite bit. The lower extremizers are their reversals.
\end{prop}
\begin{proof}
By reversing we may bound the case $S\ge P$. Then
\[
 \frac p{1-p}=1+\frac{S-P}{C-S}
 \le 1+\frac{2^n-4}{2}.
\]
Equality for $n\ge3$ requires $S=2^n-2$, $P=2$ and $C=2^n$. All proper suffixes must be palindromes. Starting with the last bit and extending one place at a time forces the last $n-1$ bits to be identical. The initial bit must differ. Such a word has no proper self-overlap and its only palindromic proper prefix has length one, proving attainment. At length two both allowed words are fair.
\end{proof}

A bound adapted to less asymmetric words is useful. If all proper palindromic ends have length at most $h$, then $P,S\le2^{h+1}-2$. Since
\[
 |p-1/2|=\frac{|S-P|}{2(2C-P-S)},
\]
for $h\le n-2$ the denominator is at least $2^{n+1}$ and $|p-1/2|\le2^{h-n}$. Thus a substantial advantage requires a long palindrome near an end. The condition of exact fairness can remain sensitive to short ends even when the advantage tends to zero.

\section{A limit for exact fairness}
In an infinite independent fair sequence let $J$ be the set of positive lengths at which the prefix is a palindrome. Write $J'$ for an independent copy. A palindrome of length $j$ requires $\floor{j/2}$ independent equalities between disjoint pairs, so
\[
 \Pr(j\in J)=2^{-\floor{j/2}}.
\]
The sum is finite. Thus $J$ is almost surely a finite subset of the positive integers.

\begin{thm}
Among uniformly selected nonpalindromic words of length $n$, the fraction with $p=1/2$ is
\[
 \Pr(J=J')+O(2^{-n/4}).
\]
The constant $\Pr(J=J')$ is strictly positive and at most one half.
\end{thm}
\begin{proof}
First sample an unrestricted word. Read the first $m=\floor{n/2}$ bits forward and the final $m$ bits backwards. They are independent and can serve as the first $m$ entries of the two infinite sequences. Consequently the equality tests through $m$ agree exactly. A discrepancy between equality of the two finite end sets and equality of the infinite sets requires at least one of the four sets to contain a length exceeding $m$. The probability is at most
\[
 4\sum_{j>m}2^{-\floor{j/2}}=O(2^{-m/2}).
\]
Removing the full-word palindromes changes any event probability by at most their probability $2^{-\floor{n/2}}$. Apply the first theorem on the remaining words.

The law of $J$ is supported on a countable collection, so some finite set has positive mass and the sum of squared masses is positive. Equality requires the two indicators at length two to match. They are independent fair bits, giving the upper bound.
\end{proof}
The same construction bounds the limiting constant from above by the collision probability for the two truncated sets through any length $m$. Subtracting twice the tail sum gives a lower bound. By contrast the forward chance itself converges in probability to one half for a random word, by taking $h=\floor{n/2}$ in the preceding advantage bound and applying the tail estimate.

\section{Independent verification}
The main computation checks suffix and prefix strings directly and uses rational arithmetic. A second calculation through length six uses states consisting of proper prefixes of either word, including the empty prefix. After a bit, an exact hit absorbs. Otherwise keep the longest suffix that is a state. Every shorter candidate is a suffix of this state, so no relevant history is lost. The hitting probability at a transient state is the average of its two successors with boundary values one and zero. The finite expected stopping time ensures uniqueness by iteration, and the program solves the system by exact elimination.

The tables count oriented words. Reversal within a group pairs each chance with its complement. The weight index is the smaller of the two bit counts. A missing end index represents an empty class. Lean 4.19.0 checked the balance equation rearrangement and the sign criterion twice. The stochastic argument and census are outside Lean. OpenAI Codex generated this work and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{Binary words of length 9}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&4&4&1/2&\texttt{110100011}\\
end&3&48&12&253/502&\texttt{110101000}\\
end&4&60&0&253/494&\texttt{110010000}\\
end&5&112&0&253/478&\texttt{110100000}\\
end&6&88&0&251/444&\texttt{101000000}\\
end&7&108&0&253/382&\texttt{110000000}\\
end&8&60&0&255/256&\texttt{100000000}\\
weight&1&16&0&255/256&\texttt{100000000}\\
weight&2&64&0&9/13&\texttt{111011011}\\
weight&3&160&0&253/378&\texttt{101000010}\\
weight&4&240&16&23/34&\texttt{101100110}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 480 nonpalindromic words include 16 with equal winning chances. Each word appears once in each grouping.
\clearpage\subsection*{Binary words of length 10}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&16&16&1/2&\texttt{1101010100}\\
end&3&76&24&509/1014&\texttt{1101001000}\\
end&4&112&12&509/1006&\texttt{1101010000}\\
end&5&202&6&509/990&\texttt{1100100000}\\
end&6&152&4&509/958&\texttt{1101000000}\\
end&7&198&2&507/892&\texttt{1010000000}\\
end&8&114&2&509/766&\texttt{1100000000}\\
end&9&122&2&511/512&\texttt{1000000000}\\
weight&1&20&0&511/512&\texttt{1000000000}\\
weight&2&80&0&509/766&\texttt{1100000000}\\
weight&3&240&4&507/748&\texttt{1001000100}\\
weight&4&400&16&255/341&\texttt{1101010101}\\
weight&5&252&48&255/379&\texttt{1100101001}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 992 nonpalindromic words include 68 with equal winning chances. Each word appears once in each grouping.
\clearpage\subsection*{Binary words of length 11}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&20&20&1/2&\texttt{11010100011}\\
end&3&148&44&1021/2038&\texttt{11010101000}\\
end&4&216&12&1021/2030&\texttt{11010010000}\\
end&5&380&8&1021/2014&\texttt{11010100000}\\
end&6&280&0&1021/1982&\texttt{11001000000}\\
end&7&364&0&1021/1918&\texttt{11010000000}\\
end&8&216&0&1019/1788&\texttt{10100000000}\\
end&9&236&0&1021/1534&\texttt{11000000000}\\
end&10&124&0&1023/1024&\texttt{10000000000}\\
weight&1&20&0&1023/1024&\texttt{10000000000}\\
weight&2&100&0&1021/1534&\texttt{11000000000}\\
weight&3&320&4&1019/1516&\texttt{10010000100}\\
weight&4&640&20&17/25&\texttt{11100110011}\\
weight&5&904&60&511/731&\texttt{11001001001}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 1984 nonpalindromic words include 84 with equal winning chances. Each word appears once in each grouping.
\clearpage\subsection*{Binary words of length 12}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&48&48&1/2&\texttt{110101010100}\\
end&3&280&92&2045/4086&\texttt{110101001000}\\
end&4&406&46&2045/4078&\texttt{110101010000}\\
end&5&736&20&2045/4062&\texttt{110100100000}\\
end&6&526&6&409/806&\texttt{110101000000}\\
end&7&682&10&2045/3966&\texttt{110010000000}\\
end&8&408&4&2045/3838&\texttt{110100000000}\\
end&9&454&2&2043/3580&\texttt{101000000000}\\
end&10&242&2&409/614&\texttt{110000000000}\\
end&11&250&2&2047/2048&\texttt{100000000000}\\
weight&1&24&0&2047/2048&\texttt{100000000000}\\
weight&2&120&0&17/25&\texttt{111101110111}\\
weight&3&440&8&511/731&\texttt{111011011011}\\
weight&4&960&24&2045/3002&\texttt{101000100010}\\
weight&5&1584&104&341/455&\texttt{110101010101}\\
weight&6&904&96&1023/1531&\texttt{110010101001}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 4032 nonpalindromic words include 232 with equal winning chances. Each word appears once in each grouping.
\clearpage\subsection*{Binary words of length 13}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&72&72&1/2&\texttt{1101010100011}\\
end&3&564&172&4093/8182&\texttt{1101010101000}\\
end&4&784&72&4093/8174&\texttt{1101010010000}\\
end&5&1424&48&4093/8158&\texttt{1101010100000}\\
end&6&1036&4&4093/8126&\texttt{1101001000000}\\
end&7&1308&4&4093/8062&\texttt{1101010000000}\\
end&8&784&4&4093/7934&\texttt{1100100000000}\\
end&9&876&0&4093/7678&\texttt{1101000000000}\\
end&10&472&0&4091/7164&\texttt{1010000000000}\\
end&11&492&0&4093/6142&\texttt{1100000000000}\\
end&12&252&0&4095/4096&\texttt{1000000000000}\\
weight&1&24&0&4095/4096&\texttt{1000000000000}\\
weight&2&144&0&4093/6142&\texttt{1100000000000}\\
weight&3&560&4&4087/6072&\texttt{1000100001000}\\
weight&4&1400&40&33/49&\texttt{1110101101011}\\
weight&5&2544&108&4093/5850&\texttt{1010010010010}\\
weight&6&3392&224&4093/6006&\texttt{1011001100110}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 8064 nonpalindromic words include 376 with equal winning chances. Each word appears once in each grouping.
\clearpage\subsection*{Binary words of length 14}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&162&162&1/2&\texttt{11010101010100}\\
end&3&1096&332&8189/16374&\texttt{11010101001000}\\
end&4&1536&176&8189/16366&\texttt{11010101010000}\\
end&5&2776&112&8189/16350&\texttt{11010100100000}\\
end&6&2018&30&8189/16318&\texttt{11010101000000}\\
end&7&2562&22&8189/16254&\texttt{11010010000000}\\
end&8&1514&10&8189/16126&\texttt{11010100000000}\\
end&9&1702&14&8189/15870&\texttt{11001000000000}\\
end&10&920&4&8189/15358&\texttt{11010000000000}\\
end&11&966&2&8187/14332&\texttt{10100000000000}\\
end&12&498&2&8189/12286&\texttt{11000000000000}\\
end&13&506&2&8191/8192&\texttt{10000000000000}\\
weight&1&28&0&8191/8192&\texttt{10000000000000}\\
weight&2&168&0&8189/12286&\texttt{11000000000000}\\
weight&3&728&12&8183/12216&\texttt{10001000001000}\\
weight&4&1960&44&2729/4004&\texttt{10010001000100}\\
weight&5&4004&180&4095/6007&\texttt{11000100010001}\\
weight&6&5936&332&4095/5461&\texttt{11010101010101}\\
weight&7&3432&300&4095/6077&\texttt{11010010100101}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 16256 nonpalindromic words include 868 with equal winning chances. Each word appears once in each grouping.
\clearpage\subsection*{Binary words of length 15}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&280&280&1/2&\texttt{110101010100011}\\
end&3&2176&632&16381/32758&\texttt{110101010101000}\\
end&4&3036&312&16381/32750&\texttt{110101010010000}\\
end&5&5464&228&16381/32734&\texttt{110101010100000}\\
end&6&3996&52&16381/32702&\texttt{110101001000000}\\
end&7&5052&32&16381/32638&\texttt{110101010000000}\\
end&8&2976&4&16381/32510&\texttt{110100100000000}\\
end&9&3328&8&16381/32254&\texttt{110101000000000}\\
end&10&1808&0&16381/31742&\texttt{110010000000000}\\
end&11&1900&0&16381/30718&\texttt{110100000000000}\\
end&12&984&0&16379/28668&\texttt{101000000000000}\\
end&13&1004&0&16381/24574&\texttt{110000000000000}\\
end&14&508&0&16383/16384&\texttt{100000000000000}\\
weight&1&28&0&16383/16384&\texttt{100000000000000}\\
weight&2&196&0&33/49&\texttt{111110111101111}\\
weight&3&896&8&16375/24504&\texttt{100010000001000}\\
weight&4&2688&60&4095/5851&\texttt{111011011011011}\\
weight&5&5964&200&3275/4888&\texttt{100011000011000}\\
weight&6&9940&484&4095/6007&\texttt{111001100110011}\\
weight&7&12800&796&8191/12155&\texttt{110010100101001}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 32512 nonpalindromic words include 1548 with equal winning chances. Each word appears once in each grouping.
\clearpage\subsection*{Binary words of length 16}
End rows group by longest proper palindromic end. Weight rows group by minority count. The witness wins with the largest forward probability in its row.
\begin{center}\renewcommand{\arraystretch}{0.99}\footnotesize\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
group&$j$&words&fair&maximum&witness\\\midrule
end&2&590&590&1/2&\texttt{1101010101010100}\\
end&3&4342&1226&32765/65526&\texttt{1101010101001000}\\
end&4&5976&688&32765/65518&\texttt{1101010101010000}\\
end&5&10778&478&32765/65502&\texttt{1101010100100000}\\
end&6&7896&152&6553/13094&\texttt{1101010101000000}\\
end&7&9994&98&32765/65406&\texttt{1101010010000000}\\
end&8&5880&24&32765/65278&\texttt{1101010100000000}\\
end&9&6558&38&32765/65022&\texttt{1101001000000000}\\
end&10&3554&6&6553/12902&\texttt{1101010000000000}\\
end&11&3750&6&32765/63486&\texttt{1100100000000000}\\
end&12&1944&4&32765/61438&\texttt{1101000000000000}\\
end&13&1990&2&32763/57340&\texttt{1010000000000000}\\
end&14&1010&2&6553/9830&\texttt{1100000000000000}\\
end&15&1018&2&32767/32768&\texttt{1000000000000000}\\
weight&1&32&0&32767/32768&\texttt{1000000000000000}\\
weight&2&224&0&6553/9830&\texttt{1100000000000000}\\
weight&3&1120&16&4095/6007&\texttt{1111011101110111}\\
weight&4&3584&68&32763/48620&\texttt{1001000010000100}\\
weight&5&8736&308&32765/48058&\texttt{1010001000100010}\\
weight&6&15904&648&6553/9362&\texttt{1010010010010010}\\
weight&7&22880&1388&16383/21845&\texttt{1101010101010101}\\
weight&8&12800&888&16383/24509&\texttt{1101001010100101}\\
\bottomrule\end{tabular}\end{center}
\lead{Census.} The 65280 nonpalindromic words include 3316 with equal winning chances. Each word appears once in each grouping.


\begin{thebibliography}{9}
\bibitem{penney} Wolfram MathWorld. \href{https://mathworld.wolfram.com/PenneysGame.html}{Penney's Game}.
\end{thebibliography}
\end{document}